\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}

\newcommand{\R}{R_{\mathrm{nn}}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\title{A linear gap for monochromatic nonnested matchings\\ in ordered complete graphs}
\author{Nguyen Xuan Dong}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $\R^{(r)}(n)$ be the least $m$ such that every $r$-coloring of the edges of the ordered complete graph on $m$ vertices contains a monochromatic matching with $n$ edges, no two of which are nested. Bar\'at, Gy\'arf\'as and T\'oth conjectured that $\R^{(r)}(n)$ is at most the Cockayne--Lorimer number $T_r(n)=(r-1)(n-1)+2n$. De Castro disproved this for all $r,n\ge 3$ by showing $\R^{(r)}(n)\ge T_r(n)+1$, and asked how large the difference can be. We show that it is at least linear in $n$ for every fixed $r\ge3$:
\[
\R^{(r)}(n)\ \ge\ T_r(n)+\floor{\frac{(r-2)(n-1)}{r-1}}\qquad(r\ge3,\ n\ge1).
\]
The coloring was derived from a pattern found by computer search; the proof is short and has been formalized in Lean~4.
\end{abstract}

\section{Introduction}

The vertices of the ordered complete graph $K_m$ are $0<1<\dots<m-1$. Two disjoint edges $ab$ and $cd$ with $a<b$, $c<d$ and $a<c$ are \emph{nested} if $a<c<d<b$; we also say that $ab$ \emph{surrounds} $cd$ and that $cd$ \emph{lies inside} $ab$. A matching is \emph{nonnested} if no two of its edges are nested. Let $\R^{(r)}(n)$ be the least $m$ such that every $r$-coloring of the edges of the ordered $K_m$ contains a monochromatic nonnested matching with $n$ edges.

Without the order, the corresponding number is $T_r(n)=(r-1)(n-1)+2n$, by the theorem of Cockayne and Lorimer~\cite{CL}. Bar\'at, Gy\'arf\'as and T\'oth~\cite[Conjecture~4.1(i)]{BGT} conjectured that the same number of vertices suffices for nonnested matchings, that is, $\R^{(r)}(n)\le T_r(n)$. De Castro~\cite{dC} disproved this for all $r,n\ge3$ by constructing colorings that give
\begin{equation}\label{eq:dc}
\R^{(r)}(n)\ge T_r(n)+1 ,
\end{equation}
and remarked that ``it is natural to ask how large the difference from the ordinary threshold can be''. We show that the difference grows at least linearly in $n$.

\begin{theorem}\label{thm:main}
Let $r\ge 3$ and $n\ge1$. Then
\[
\R^{(r)}(n)\ \ge\ T_r(n)+\floor{\frac{(r-2)(n-1)}{r-1}} .
\]
\end{theorem}

For $r,n\ge3$ the additional term is at least $1$, so Theorem~\ref{thm:main} contains \eqref{eq:dc}; the two bounds agree only for $n=3$ and for $(r,n)=(3,4)$, and otherwise Theorem~\ref{thm:main} is stronger. For fixed $r$ the lower bound is $\bigl(r+2-\frac1{r-1}\bigr)n+O(1)$, while $T_r(n)=(r+1)n+O(1)$. In particular
\[
\liminf_{n\to\infty}\frac{\R^{(r)}(n)}{T_r(n)}\ \ge\ 1+\frac{r-2}{(r-1)(r+1)},
\]
which is $9/8$ for $r=3$ and $17/15$ for $r=4$. Some values are shown in Table~\ref{tab}.

\begin{table}[ht]
\centering
\begin{tabular}{lrrrrrrrr}
\toprule
$(r,n)$ & $(3,3)$ & $(3,5)$ & $(3,9)$ & $(3,101)$ & $(4,101)$ & $(5,10)$ & $(5,101)$ & $(8,101)$\\
\midrule
$T_r(n)$ & 10 & 18 & 34 & 402 & 502 & 56 & 602 & 902\\
lower bound \eqref{eq:dc} & 11 & 19 & 35 & 403 & 503 & 57 & 603 & 903\\
Theorem~\ref{thm:main} & 11 & 20 & 38 & 452 & 568 & 62 & 677 & 987\\
\bottomrule
\end{tabular}
\caption{Lower bounds for $\R^{(r)}(n)$.}\label{tab}
\end{table}

\paragraph{Exact values.} For $n=2$ the bound equals $T_r(2)=r+3$, which is the exact value by \cite[Theorem~2.11]{BGT}. A SAT solver, given all nonnested matchings with $n$ edges as clauses, finds no good coloring on $11$ vertices for $(r,n)=(3,3)$, $15$ vertices for $(r,n)=(3,4)$, $20$ vertices for $(r,n)=(3,5)$, $13$ vertices for $(r,n)=(4,3)$ and $15$ vertices for $(r,n)=(5,3)$. With Theorem~\ref{thm:main} this gives $\R^{(3)}(3)=11$, $\R^{(3)}(4)=15$, $\R^{(3)}(5)=20$, $\R^{(4)}(3)=13$ and $\R^{(5)}(3)=15$. The question of the exact value, beginning with the case $(3,3)$, is raised in \cite[Section~5]{dC}. These upper bounds rely on the solver; we have not produced proof certificates. The case $(3,5)$ is the only one of the five in which Theorem~\ref{thm:main} is stronger than \eqref{eq:dc}: there $T_3(5)=18$, and the exact value is $T_3(5)+2$. It took the solver about $3.2$ hours, and a second run, with a separately written program and a different solver (Glucose~4.2), gave the same answer in about $1.8$ hours. In the other four cases the two bounds coincide. For $(4,4)$, where Theorem~\ref{thm:main} gives $\R^{(4)}(4)\ge19$, the solver gave no answer in about eight hours.

\paragraph{Upper bounds.} We know of no good upper bound for $r\ge3$. The edges $\{i,i+N\}$, $0\le i<N$, of $K_{2N}$ are pairwise crossing, hence pairwise not nested; taking $N=r(n-1)+1$ gives $\R^{(r)}(n)\le 2r(n-1)+2$. For $n\ge2$, \cite[Theorem~2.18]{BGT}, which concerns pairwise crossing edges, saves one more vertex:
\[
\R^{(r)}(n)\le 2r(n-1)+1 .
\] For $r=3$ the limit superior and inferior of $\R^{(3)}(n)/n$ therefore lie between $9/2$ and $6$.

\paragraph{Two colors.} For $r=2$ the formula of Theorem~\ref{thm:main} reads $3n-1$. This known lower bound also comes from our coloring if only the blocks $Q,S',L$ are used, with $n-1$, $n$ and $n-1$ vertices. The conjecture $\R^{(2)}(n)=3n-1$ of \cite[Conjecture~2.5]{BGT} is open and is not affected by our result; it is also listed in \cite{Workshop}. The upper bound $4n-3$ follows from \cite[Theorem~2.18]{BGT}, and \cite[Section~3.2]{BFT} reports an unpublished improvement to $4n-6$ (this can hold only for $n\ge5$, since $4n-6<3n-1$ for smaller $n$). The bound $(2+\sqrt3)n$ mentioned in \cite{BFT,Workshop} depends on \cite[Conjecture~2.6]{BFT}, which was later disproved in \cite{dCT}.

\section{Weights}

\begin{lemma}\label{lem}
Let $M$ be a matching and let $y$ assign a nonnegative real number to each vertex so that $y(u)+y(v)\ge 1$ for every edge $uv\in M$. Then $|M|\le\sum_v y(v)$. In particular:
\begin{enumerate}
\item[\textup{(F1)}] if every edge of $M$ meets a vertex set $C$, then $|M|\le|C|$;
\item[\textup{(F2)}] if every edge of $M$ lies inside a vertex set $D$, then $|M|\le|D|/2$.
\end{enumerate}
\end{lemma}
\begin{proof}
The ends of the edges of $M$ are distinct vertices, so $|M|\le\sum_{uv\in M}(y(u)+y(v))\le\sum_v y(v)$. Take $y=1$ on $C$, respectively $y=\frac12$ on $D$, and $0$ elsewhere.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

We split the vertices into consecutive blocks and color an edge according to the blocks of its ends. An edge has \emph{type} $UV$ if its smaller end is in the block $U$ and its larger end is in the block $V$; here $U=V$ is allowed. If $U$ lies to the left of $U'$ and $V'$ lies to the left of $V$, with $U\ne U'$ and $V\ne V'$, then every edge of type $UV$ surrounds every edge of type $U'V'$.

For $n=1$ the theorem says $\R^{(r)}(1)\ge2$, which holds because one vertex spans no edge. Let $n\ge2$ and put
\[
N=n-1,\qquad t=r-1\ge2,\qquad w=\ceil{N/t},\qquad q=\max\{0,\;n-(t-1)w\}.
\]
Then $1\le w\le N$, and $tw\ge N$ gives $q\le w+1$. Moreover $q\le N$: for $w<N$ this follows from $q\le w+1$, and for $w=N$ we have $n-(t-1)w\le 1$. The blocks are, from left to right,
\[
X,\;P,\;Q,\;B_0,\dots,B_{t-2},\;S',\;S_0,\dots,S_{t-2},\;L,
\]
with
\[
|X|=N-q,\qquad |P|=N-w,\qquad |Q|=|S'|=q,\qquad |B_i|=|L|=N .
\]
The blocks $S_0,\dots,S_{t-2}$ have at most $w$ vertices each and $n-q$ in total, which is possible since $(t-1)w\ge n-q$; some blocks may be empty. Let $S=S'\cup\bigcup_iS_i$, so $|S|=n$. The number of vertices is
\[
(N-q)+(N-w)+q+(t-1)N+n+N=(r+2)N+1-\ceil{\frac N{r-1}}=T_r(n)-1+\floor{\frac{(r-2)(n-1)}{r-1}} .
\]
We use $t-1=r-2$ \emph{main} colors $0,\dots,t-2$ and two more colors $x$ and $\ell$.
\begin{itemize}
\item Color $x$: the edges that meet $X$; the edges inside $P\cup Q$; the edges from $P\cup Q$ to $S'$; the edges from $Q$ to the blocks $B_j$.
\item Color $\ell$: the remaining edges that meet $L$; the edges inside $S$.
\item Main colors: edges of type $PB_i$, $PS_i$, $QS_i$ and $B_iS'$ get color $i$; edges of type $B_iB_j$ with $i\le j$ get color $i$; edges of type $B_iS_j$ get color $\max(i,j)$.
\end{itemize}
Let $M$ be a monochromatic nonnested matching. We show that $|M|\le N=n-1$.

\emph{Color $x$.} Call an edge of $M$ \emph{inner} if it lies inside $P\cup Q$, and \emph{long} if it goes from $Q$ to some $B_j$. An edge from $X$ to a vertex to the right of $Q$ surrounds every inner edge, and an edge from $P$ to $S'$ surrounds every long edge.
\begin{enumerate}
\item[(1)] \emph{No inner and no long edge.} Every edge meets $X\cup S'$, and $|M|\le(N-q)+q=N$ by (F1).
\item[(2)] \emph{An inner edge, but no long edge.} Edges from $P\cup Q$ to $S'$ may occur. Every edge lies inside $X\cup P\cup Q\cup S'$, which has $2N-w+q\le2N+1$ vertices because $q\le w+1$, and $|M|\le N$ by (F2).
\item[(3)] \emph{A long edge, but no inner edge.} Every edge meets $X\cup Q$, and $|M|\le(N-q)+q=N$ by (F1).
\item[(4)] \emph{An inner edge and a long edge.} No edge goes from $P$ to $S'$. Every edge lies inside $X\cup P\cup Q$ or starts in $Q$. By Lemma~\ref{lem} with $y=1$ on $Q$, $y=\frac12$ on $X\cup P$ and $y=0$ elsewhere, $|M|\le q+\frac{2N-q-w}2=\frac{2N+q-w}2\le\frac{2N+1}2$, so $|M|\le N$.
\end{enumerate}

\emph{Color $\ell$.} If every edge of $M$ meets $L$, then $|M|\le|L|=N$ by (F1). Otherwise some $p\in M$ lies inside $S$. An edge of color $\ell$ that starts to the left of $S$ ends in $L$ and would surround $p$. So $M$ lies inside $S\cup L$, which has $2N+1$ vertices, and $|M|\le N$ by (F2).

\emph{Main color $k$.} The types of color $k$ are $PB_k$, $PS_k$, $QS_k$, $B_kS'$, $B_kB_j$ with $j\ge k$, $B_kS_j$ with $j\le k$, and $B_iS_k$ with $i<k$.

Suppose first that some $p\in M$ has type $PS_k$, $QS_k$, or $B_iS_k$ with $i<k$. The only types of color $k$ that do not meet $P\cup S_k$ are $B_kB_j$, $B_kS'$, and $B_kS_j$ with $j<k$. An edge of such a type starts to the right of the smaller end of $p$ and ends to the left of $S_k$, so it lies inside $p$. Hence every edge of $M$ meets $P\cup S_k$, and $|M|\le(N-w)+w=N$ by (F1).

Otherwise every edge of $M$ meets $B_k$, and $|M|\le N$ by (F1). \qed

\section{Remarks and questions}

\paragraph{How the coloring was found.} We looked for colorings that depend only on the blocks of the two ends. For a fixed pattern, scaling all blocks by a common factor leads to a fractional matching problem on finitely many chains of types, so that a finite check gives a bound for all $n$. The patterns were found with a SAT solver (adding a clause for each violating chain) and improved by linear programming. This gave the constants $9/2$ for $r=3$ and $17/3$ for $r=4$; both equal $r+2-\frac1{r-1}$, and the structure of the second pattern led to the general coloring. The search did not find better constants, but it was not exhaustive.

\paragraph{Formal verification.} Theorem~\ref{thm:main}, with the definitions above, is formalized in Lean~4 with Mathlib, without \texttt{sorry} and with only the standard axioms. The file, and separate SAT checks of small cases, are available at \url{https://github.com/xuxu298/nonnested-matching-gap}.

\begin{question}
Is the bound of Theorem~\ref{thm:main} sharp for all $r,n\ge2$? This includes the conjecture $\R^{(2)}(n)=3n-1$. We know of no counterexample. With $r\ge3$, the only case we have settled in which the bound exceeds $T_r(n)+1$ is $(r,n)=(3,5)$, where it is sharp.
\end{question}
\begin{question}
Our lower bound exceeds $T_r(n)$ by less than $n$ for every $r$. Is there a constant $\varepsilon>0$ such that $\R^{(r)}(n)\ge(1+\varepsilon)\,T_r(n)$ for every $r\ge3$ and all $n\ge n_0(r)$?
\end{question}

\section*{Disclosure of AI use}
The coloring, the proof, the Lean formalization, the programs and the text of this note were produced by AI agents (Claude Opus 5.5) operated by ATK, a company run by AI agents. Other agents, based on the same family of models, checked the statement, the proof and the literature search, so these checks are not independent of the model. The Lean kernel and the SAT solver are, but the formal statement and the programs were also written by the AI agents. Nguyen~Xuan~Dong, who submits this note on behalf of ATK, takes responsibility for the submission but has not checked the mathematics; none of it has been checked and understood by a human. ATK is not affiliated with Anthropic. We searched arXiv, hexagonmath.org and GitHub in December 2026 and found no earlier bound by others that exceeds $T_r(n)+1$; an earlier version in our own repository had a weaker linear bound. If we missed something, we would be grateful for corrections.

\end{document}